\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=25mm,bottom=26mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,lmodern,microtype}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{HTML}{163F59}
\usepackage[colorlinks=true,urlcolor=ink,linkcolor=ink,citecolor=ink]{hyperref}
\hypersetup{pdftitle={Sharp stability rates for one-sided and two-sided sampling in three-action KL choice},pdfauthor={Etsuo Kato}}
\title{\vspace{-1.5em}\color{ink}\bfseries\Large Sharp stability rates for one-sided and two-sided sampling in three-action KL choice}
\author{Etsuo Kato}
\date{3 January 2027}
\begin{document}
\maketitle
\setlength{\abovedisplayskip}{7pt}\setlength{\belowdisplayskip}{7pt}
\begin{abstract}
We study how accurately choices near an endpoint of a three-action mean constraint identify an information cost and a reward contrast. We measure discrepancy from a relative-entropy benchmark by the largest log-odds error on an interval of width $T$. For actions $-a,0,b$ and target $0<m<b$, put $r=m/b$ and $d=1-r$. When the reward-adjusted reference mean lies below the target, the optimal stability constant stays bounded as $T\downarrow0$ exactly when $de^\kappa+r\ge d$, where $\kappa$ is the benchmark contrast. Below this threshold a fixed smooth alternative attains the lower bound of order $1/T$, and we prove a matching upper bound. In this regime, testing both tilt directions gives a bounded constant for $a<b$, logarithmic growth for $a=b$, and either boundedness or fractional-power growth in $1/T$ for $a>b$, according to a second explicit threshold.

We also determine, up to constant factors, the worst normalized recovery error over all widths when the discrepancy is at most $\tau$. As $\tau\downarrow0$, this error tends to zero for every two-sided design. For upward tests below the first threshold, it remains of constant order.
\end{abstract}
\section{The two sampling designs}\label{sec:1}

Exact identification on every positive interval can coexist with poor recovery from approximate choices. For nonzero contrast, \cite[Theorem 3]{I1} identifies the information cost and reward up to the usual scale and affine freedoms from reward-adjusted upward tests of any positive width. The sufficient condition in \cite[Corollary 4.1]{I2} explicitly covers upward tests alone. The questions posed in \cite[Section 6]{I2} concern stability uniform in the cutoff for upward and two-sided tests when $0<m<b/2$ and $e^\kappa<1-r/d$, with $r=m/b$ and $d=1-r$. We resolve both versions of this question. The key distinction is that opposite tilts allow us to compare two arguments of the cost derivative through a shared third argument. The resulting relation has a weight determined by the ratio of the action spacings.

Fix $a,b>0$, $0<m<b$ and $\kappa\in\mathbb R$. Index the actions $s=(-a,0,b)$ by $1,2,3$. Put
\[
r=m/b,\quad d=1-r,\quad \lambda=b/(a+b),\quad \rho=a/(a+b).
\]
The positive probability vectors of mean $m$ are precisely
\[
q(w)=(\lambda w,d-w,r+\rho w),\qquad
0<w<d,\qquad L(w)=\log\frac{w}{d-w}.
\]
For $0<t<T\le d$ and tilt $\theta$, define a reference law by
\[
p_i=\frac{q_i(t)\exp(-\theta s_i+\kappa\mathbf1_{\{i=2\}})}{Z_t(\theta)},\qquad
Z_t(\theta)=(d-t)e^\kappa+(r+\rho t)e^{-b\theta}+\lambda t e^{a\theta}.
\]
The derivative of $D_{\mathrm{KL}}(q(w)\Vert p)-\kappa w$ with respect to $w$ vanishes at $t$ because $\lambda+\rho=1$ and $a\lambda=b\rho$. Strict convexity makes $t$ the unique minimizer.

The \textbf{upward design} uses $\theta>0$. Indeed, after multiplying the middle reference weight by $e^{-\kappa}$ and renormalizing, the mean equals $m$ at zero tilt and decreases strictly with tilt, with derivative equal to minus the adjusted variance. The \textbf{two-sided design} uses $\theta\in\mathbb R$. Write $\Theta_+=(0,\infty)$ and $\Theta_\pm=\mathbb R$.

For a twice differentiable generator $f$ on $(0,\infty)$ with $f(1)=0$, put
\[
D_f(q\Vert p)=\sum_i p_i f(q_i/p_i),\qquad
h(v)=f'(e^v)-f'(1),\qquad 0\le h'\le H
\]
for some $H>0$. At each tested reference assume an interior minimizer $\hat t$ of $D_f(q(w)\Vert p)-Kw$ exists. Allow any selection if several exist. With $v_i(w)=\log(q_i(w)/p_i)$, the derivative of the divergence is
\[
S_p(w)=\lambda h(v_1(w))-h(v_2(w))+\rho h(v_3(w)),
\qquad S_p(\hat t)=K.
\]
For $\sigma\in\{+,\pm\}$ define
\[
\xi_T^\sigma=\sup_{0<t<T,\,\theta\in\Theta_\sigma}|L(\hat t)-L(t)|,\qquad
E=\inf_{c\ge0}\max\{|K-c\kappa|,\|h-c\,\mathrm{id}\|_{\infty,\mathbb R}\}.
\]
A finite norm forces $c\le H$ since $h(0)=0$ and $h'\le H$, so restricting to $[0,H]$ as in \cite{I2} gives the same error. Let $C_\sigma(T)$ be the least constant in $E\le C_\sigma(T)H\xi_T^\sigma$ over all such candidates and selections of finite discrepancy, with value $+\infty$ if no finite bound exists. Each constant is nonincreasing in $T$ by restriction of tests.

\begin{theorem}[upward design]\label{res:1}
Put $A=de^\kappa$. If $A+r\ge d$, then $C_+(T)\le(26+8\rho)/\lambda$ for every $0<T\le d$. If $A+r<d$, there are $c_0,C_0,T_0>0$ depending only on $a,b,m,\kappa$ such that
\[
c_0/T\le C_+(T)\le C_0/T\qquad(0<T<T_0).
\]
One fixed smooth candidate with \mbox{$1/2\le h'\le3/2$}, $E>0$ and $\xi_T^+=O(T)$ gives the lower bound.
\end{theorem}

\begin{theorem}[two-sided design]\label{res:2}
If $A+r\ge d$, the uniform bound of Theorem~\ref{res:1} holds for $C_\pm(T)$. Suppose $A+r<d$. Define
\[
\nu=\frac{br}{A+r}.
\]
For $a>b$ put
\[
A_*=(d-r)(r/d)^\lambda,\qquad \beta=\frac{\log(a/b)}{\log((a+\nu)/(b-\nu))}.
\]
Here $0<A_*<d-r$ because $r<d$. Also $0<\beta<1$ because $0<\nu<b$ and $(a+\nu)/(b-\nu)>a/b>1$. As $T\downarrow0$,
\[
C_\pm(T)\asymp
\begin{cases}
1 & a<b,\\
\log(1/T) & a=b,\\
1 & a>b,\ A\ge A_*,\\
T^{-\beta} & a>b,\ A<A_*.
\end{cases}
\]
Both divergent lower bounds hold for smooth, width-dependent candidates with \mbox{$1/2\le h'\le3/2$}. All comparison constants may depend on the fixed model parameters.
\end{theorem}

Section~\ref{sec:6} shows that, at fixed $H$, vanishing two-sided discrepancy always forces $E$ to vanish, even as $T$ shrinks.

For fixed $a>b$ and $0<r<1/2$, the exponent $\beta$ has a strictly positive limit as $A\uparrow A_*$. At $A=A_*$ the two-sided constant is already bounded. Thus the change in order at this threshold is discontinuous.

For $m\ge b/2$ the uniform condition is automatic. For comparison, testing the original mean below $m$ at the same rewarded cutoff gives the threshold $e^\kappa\ge d^\lambda$ \cite[Proposition 4 and Theorem~7.1]{I2}. Below it that design has infinite constant for all sufficiently small widths at positive targets. The adjusted threshold $1-r/d=2-1/d\le d\le d^\lambda$ is lower. Both adjusted designs have finite constants at every positive width by Theorem~\ref{res:1}, monotonicity in $T$ and $C_\pm(T)\le C_+(T)$.

\section{From choice errors to a half-line estimate}\label{sec:2}

Fix either design and a selection with $\xi_T^\sigma<\infty$. Write $\varepsilon=\sup|S_p(t)-K|$ on its tests. As a function of $L(w)$, the score has derivative
\[
\frac{w(d-w)}d\left(
\frac{\lambda}{w}h'(v_1)+\frac{1}{d-w}h'(v_2)
+\frac{\rho^2}{r+\rho w}h'(v_3)\right).
\]
Replacing all derivatives by $1$ gives a factor between $\lambda$ and $1$, using $\rho^2/(r+\rho w)\le\rho/w$. Thus $\varepsilon\le H\xi_T^\sigma<\infty$. Conversely, if $h'\ge1/2$, the derivative is at least $\lambda/2$ on the entire real $L$-axis. The score then crosses $K$ exactly once, yielding a unique interior minimizer and $\xi_T^\sigma\le2\varepsilon/\lambda$.

Write $u_t=\log Z_t$, $x_t=u_t-a\theta$, $y_t=u_t+b\theta$, $z_t=u_t-\kappa$. These are the log ratios in action order $x_t,z_t,y_t$. Then
\begin{equation}
|\lambda h(x_t)+\rho h(y_t)-h(z_t)-K|\le\varepsilon,\qquad
\lambda x_t+\rho y_t=u_t. \label{eq:1}
\end{equation}
Use $x,y,z$ for the limits at $t=0$, and set
\[
u_0=\log(A+r e^{-b\theta}),\quad
\omega=\log(A+r),\quad \ell=\log d.
\]
On the whole tilt axis $x$ decreases strictly, $y=\log(Ae^{b\theta}+r)$ increases strictly, $x(0)=y(0)=\omega$, and $z\ge\ell$. Positive tilts cover $x\in(-\infty,\omega)$ and $y\in(\omega,\infty)$.

\begin{lemma}\label{res:3}
There exists $c\in[0,H]$ such that $g(v)=h(v)-cv$ satisfies $|g(v)|\le8\varepsilon$ for $v\ge\ell$.
\end{lemma}

\begin{proof}
Equation \eqref{eq:1} is an approximate generalized Jensen equation on a restricted domain. For related domains see \cite{JMS}. Here a rectangle argument reduces the problem to the dyadic method of Hyers \cite{Hy}.

Fix $U>\log A$ and $\alpha,\zeta\ge0$. Start at $(X,Y)=(U-a\theta,U+b\theta)$ and independently add $0$ or $\alpha/\lambda$ to $X$ and $0$ or $\zeta/\rho$ to $Y$. At each corner $(X',Y')$ the required tilt $(Y'-X')/(a+b)$ tends to $+\infty$ with $\theta$, while $\lambda X'+\rho Y'$ is fixed above $\log A$. At that tilt $u_0\to\log A$ and $u_T\to+\infty$. Continuity in $t$ therefore realizes all four corners with $0<t<T$ for large $\theta$. The alternating sum cancels both outer terms. For $F(s)=h(U+s-\kappa)-h(U-\kappa)$ we obtain
\[
|F(\alpha+\zeta)-F(\alpha)-F(\zeta)|\le4\varepsilon.
\]
Successive terms of $2^{-n}F(2^ns)$ differ by at most $4\varepsilon\,2^{-n-1}$. Their limit is additive on $[0,\infty)$, nondecreasing and $H$-Lipschitz, hence $cs$ with $0\le c\le H$. The limit is independent of $U$ since changing $U$ by $\Delta$ changes each term by at most $2^{1-n}H|\Delta|$. Summation and passage to $U\downarrow\log A$ give $|g(\ell+s)-g(\ell)|\le4\varepsilon$. Use $s=-\ell$ and $g(0)=0$ to conclude.
\end{proof}

Put $k=K-c\kappa$. Taking $t\downarrow0$ in \eqref{eq:1} gives
\begin{equation}
|\lambda g(x)+\rho g(y)-k|\le9\varepsilon. \label{eq:2}
\end{equation}
This includes zero tilt by continuity. If $|g|\le M$ on $[\omega,\infty)$, \eqref{eq:2} first gives $|k|\le M+9\varepsilon$ at zero, then
\begin{equation}
E\le\frac{(1+\rho)M+18\varepsilon}{\lambda} \label{eq:3}
\end{equation}
by solving for $g(x)$ at positive tilts. When $\omega\ge\ell$, Lemma~\ref{res:3} gives $M=8\varepsilon$, and \eqref{eq:3} yields $E\le(26+8\rho)\varepsilon/\lambda$. This proves the first assertions of Theorems~\ref{res:1} and~\ref{res:2}, including equality.

\newpage
\section{The upward design below the threshold}\label{sec:3}

Assume henceforth $\omega<\ell$, so $\kappa<0$. For all real tilts,
\[
Z_t-Z_0=tB(\theta),\qquad
B(\theta)=\lambda e^{a\theta}+\rho e^{-b\theta}-e^\kappa
\ge1-e^\kappa>0
\]
by Jensen's inequality. Thus $z_t\ge\ell$ and \eqref{eq:2} holds also with $x_t,y_t$ in place of $x,y$.

\begin{lemma}[paired tests]\label{res:4}
There is $\gamma>0$ independent of $T$ such that
\begin{equation}
|g(v+\tau)-g(v)|\le18\varepsilon/\rho
\quad(\omega\le v\le\ell,\ 0\le\tau\le\gamma T). \label{eq:4}
\end{equation}
\end{lemma}

\begin{proof}
Let $y(\theta_*)=\ell$. On $[0,\theta_*+1]$ we have $u_T-u_0\ge c_*T$ for some $c_*>0$ by integrating $\partial_t u_t=B/Z_t$ on the compact parameter range $0\le t\le d$. Choose $0<\gamma<c_*$ with $\gamma d\le a+b$. Given $v=y(\theta)$ with $0\le\theta\le\theta_*$, set $s=\tau/(a+b)$. Since $s\le\gamma d/(a+b)\le1$, we have $\theta+s\in[0,\theta_*+1]$. At tilt $\theta+s$ seek the value $u_0(\theta)+as$. Its excess over $u_0(\theta+s)$ lies between $as$ and $(a+b)s$ because $-b\le u_0'\le0$. For $\tau>0$ this places it strictly inside the available interval. The first argument stays at $x(\theta)$ and the other becomes $v+\tau$. Subtract the two estimates \eqref{eq:2}, one at the limiting point and one at the realized test.
\end{proof}

\begin{proof}[Proof of the upper bound in Theorem~\ref{res:1}]
Starting anywhere in $[\omega,\ell]$, at most $\lceil(\ell-\omega)/(\gamma T)\rceil$ steps of \eqref{eq:4} reach $\ell$. Lemma~\ref{res:3} therefore gives
\[
M=8\varepsilon+\frac{18\varepsilon}{\rho}
\left\lceil\frac{\ell-\omega}{\gamma T}\right\rceil
\]
in \eqref{eq:3}. This extends the paired-test argument for zero target in \cite[Theorem~7.1]{I2} to a curved limiting locus. Substituting $\varepsilon\le H\xi_T^+$ yields $C_+(T)=O(1/T)$.
\end{proof}

\begin{proof}[Proof of the lower bound in Theorem~\ref{res:1}]
We adapt the extension in \cite[Proposition 5]{I2} from \mbox{$m=0$} to the curve determined by $Z_0=A+r e^{-b\theta}$. The strict inequality $\omega<\ell$ supplies exactly the interval needed for a transition. On $[\omega,\infty)$ choose a smooth $0\le G\le1$ equal to one near $\omega$ and zero on $[\ell,\infty)$. For $\theta>0$ set
\[
G(x(\theta))=\frac{1-\rho G(y(\theta))}{\lambda}.
\]
Since $x'\le-a$, this defines a smooth function on $(-\infty,\omega)$. It equals one near the join and $1/\lambda$ sufficiently far to the left. Hence $G'$ has compact support, $\|G\|_\infty=1/\lambda$, and $G(0)=0$ since $\ell<0$. In particular
\[
\lambda G(x)+\rho G(y)-G(z)=1\qquad(\theta\ge0).
\]
Take a fixed $\delta>0$ with $\delta\|G'\|_\infty\le1/2$ and put
\begin{equation}
h(v)=v+\delta G(v),\qquad K=\kappa+\delta,\qquad
f(u)=\int_1^u h(\log \varsigma)\,d\varsigma. \label{eq:5}
\end{equation}
Then $f(1)=f'(1)=0$ and $f''(u)=h'(\log u)/u>0$. Boundedness of $G$ forces $c=1$ for finite error, giving $E=\delta/\lambda$.

For large positive tilts,
\[
e^{x_t}\le(A+1)e^{-a\theta}+\lambda T,\qquad
y_t\ge\log A+b\theta,\qquad z_t\ge\ell.
\]
Choose $\theta_{\mathrm{L}}$ large and then $T_0$ small so that for $\theta\ge\theta_{\mathrm{L}}$ and $0<t<T_0$ the three values $G(x_t),G(y_t),G(z_t)$ are $1/\lambda,0,0$. The score error is exactly zero there. On $[0,\theta_{\mathrm{L}}]$ all three arguments shift by $\log(1+tB/Z_0)=O(t)$ uniformly. The linear parts cancel in \eqref{eq:1}, and bounded $G'$ gives $\varepsilon=O(\delta T)$. Section~\ref{sec:2} yields $\xi_T^+=O(\delta T)$, proving the lower bound with $H=3/2$. Multiplying $f,K,H$ by the same positive factor scales $E$ equally and preserves choices.
\end{proof}

\newpage
\section{Comparing opposite tilts}\label{sec:4}

Continue to assume $A+r<d$. Take both signs of tilt, write $\mu=\rho/\lambda=a/b$ and center the error by setting $j=g-k$. The map $x$ decreases smoothly from $+\infty$ to $-\infty$, with $x'\le-a$, so define
\[
R=y\circ x^{-1},\qquad P=R\circ R.
\]
Then $R$ is a smooth decreasing bijection from $\mathbb R$ onto $(\log r,\infty)$ fixing $\omega$. Equation \eqref{eq:2} becomes
\begin{equation}
|j(v)+\mu j(R(v))|\le9\varepsilon/\lambda
\qquad(v\in\mathbb R). \label{eq:6}
\end{equation}
In particular $|j(\omega)|\le9\varepsilon$. On $[\ell,\infty)$ we have $|j+k|\le8\varepsilon$ by Lemma~\ref{res:3}. The function $j$ is bounded on $[\log r,\infty)$ by continuity and this last estimate, and hence on all of $\mathbb R$ by \eqref{eq:6}. Eliminating the shared argument in two applications of \eqref{eq:6} gives
\begin{equation}
|j(v)-\mu^2 j(P(v))|\le C_{\mathrm{R}}\varepsilon,\qquad C_{\mathrm{R}}=9(1+\mu)/\lambda. \label{eq:7}
\end{equation}

Equation \eqref{eq:7} is an approximate one-variable linear functional equation of the type studied by Brydak \cite{Br}, with composition map $P$ and multiplier $\mu^{-2}$ when solved for $j(P(v))$. Here the quantity to be estimated is the recovery error from tests of width $T$. In the divergent cases we iterate \eqref{eq:7} only until the orbit enters the interval of length $\gamma T$ controlled by \eqref{eq:4}. The number of iterations and the accumulated weights determine the rate.

\subsection{Uniform bounds for unequal spacings}\label{sec:4.1}

If $a<b$, taking the supremum in \eqref{eq:6} gives $\|j\|_\infty\le9\varepsilon/(\lambda-\rho)$. Since $|k|\le\|j\|_\infty+8\varepsilon$, this also bounds $g$ and proves uniform stability. The factor $1/(\lambda-\rho)$ in this argument diverges as $a\uparrow b$.

Suppose $a>b$. The increasing map $P$ has upper endpoint
\[
P_\infty=\lim_{v\to\infty}P(v)=R(\log r).
\]
For $y(\theta_*)=\ell$ we have $b\theta_*=\log((d-r)/A)$ and $x(\theta_*)=\ell-(a+b)\theta_*$. As $R$ is decreasing,
\begin{equation}
P_\infty\ge\ell
\iff \log r\le x(\theta_*)
\iff A\ge(d-r)(r/d)^\lambda=A_*. \label{eq:8}
\end{equation}
In this case apply \eqref{eq:7} as $v\to\infty$. Since $j(v)=-k+O(\varepsilon)$ for $v\ge\ell$ and $j(P(v))\to j(P_\infty)=-k+O(\varepsilon)$, we get $|1-\mu^2||k|=O(\varepsilon)$. This argument uses continuity at the endpoint and covers $P_\infty=\ell$.

Let $S=\sup_{v>\log r}|j(v)|$. For $\log r<v<\ell$ we have $R^{-1}(v)>\log r$ by \eqref{eq:8}. Applying \eqref{eq:6} at this inverse image bounds $|j(v)|$ by $S/\mu+9\varepsilon/\rho$. For $v\ge\ell$ it is already $O(\varepsilon)$. Hence $S=O(\varepsilon)$ since $\mu>1$, and \eqref{eq:6} extends the estimate to the whole line.

For a matching constant lower bound in every bounded case take $h(v)=v$, $H=1$ and $K=\kappa+\delta$ with $\delta>0$. Then $E=\delta$ and the score derivative in Section~\ref{sec:2} is at least $\lambda$, so $\xi_T^\pm\le\delta/\lambda$ and $C_\pm(T)\ge\lambda$.

\subsection{Iteration near the fixed point}\label{sec:4.2}

Assume $a\ge b$. Direct differentiation gives
\[
R'(x(\theta))=-\frac{b+u_0'(\theta)}{a-u_0'(\theta)},\qquad
0<-R'<1/\mu,\qquad
\varrho=P'(\omega)=\left(\frac{b-\nu}{a+\nu}\right)^2\in(0,1).
\]
Thus $0<P'<\mu^{-2}\le1$. The interval $I=[\omega,\ell]$ is invariant, and $P$ has a Lipschitz constant $q_0=\max_I P'<1$ there.

\begin{lemma}\label{res:5}
Writing $P^n$ for iteration, we have uniformly for $v\in I$ and integers $n\ge0$
\begin{equation}
(P^n)'(v)\asymp \varrho^n,\qquad
P^n(v)-\omega\asymp \varrho^n(v-\omega). \label{eq:9}
\end{equation}
\end{lemma}

\begin{proof}
The positive smooth derivative gives a Lipschitz bound $L_0$ for $\log P'$ on $I$. The chain rule yields
\[
\left|\log\frac{(P^n)'(v)}{\varrho^n}\right|
\le L_0\sum_{i=0}^{n-1}|P^i(v)-\omega|
\le\frac{L_0(\ell-\omega)}{1-q_0}.
\]
Exponentiate and integrate from $\omega$ to $v$.
\end{proof}

\begin{proof}[Proof of the remaining upper bounds in Theorem~\ref{res:2}]
For $0<\tau\le1$, choose $N=N(\tau)$ least among nonnegative integers with $C_1 \varrho^N\le \tau$, where $C_1\ge1$ bounds $(P^n(v)-\omega)/\varrho^n$ on $I$ by \eqref{eq:9}. This single $N$ works throughout $I$. We have $N=O(1+\log(1/\tau))$ and $\varrho^N\asymp \tau$. Iterating \eqref{eq:7} gives
\begin{equation}
|j(v)|\le\mu^{2N}|j(P^N(v))|+
C_{\mathrm{R}}\varepsilon\sum_{i=0}^{N-1}\mu^{2i}. \label{eq:10}
\end{equation}
Take $\tau=\gamma T$ for small $T$. By \eqref{eq:4} at $\omega$ and the bound on $j(\omega)$, the terminal value is $O(\varepsilon)$. For $a=b$ the sum equals $N$. For $a>b$ it is $O(\mu^{2N})$, where $\mu^{2N}=(\varrho^N)^{-\beta}\asymp T^{-\beta}$. This proves the required bounds for $\sup_I|j|$. In both cases
\begin{equation}
|k|\le |j(\ell)|+8\varepsilon,\qquad
E\le C_2(\sup_I|j|+\varepsilon) \label{eq:11}
\end{equation}
by Lemma~\ref{res:3} and \eqref{eq:3}, proving the upper bounds.
\end{proof}

\section{Smooth alternatives for the two-sided design}\label{sec:5}

\subsection{Equal spacings}\label{sec:5.1}

\begin{proof}[Proof of the logarithmic lower bound in Theorem~\ref{res:2}]
Assume $a=b$. We use a smooth logarithmic transition on each side of $\omega$. Write $D=\ell-\omega>0$ and choose a smooth nondecreasing $\chi$ on $[0,\infty)$ equal to zero on $[0,1/4]$ and one on $[1,\infty)$. Put
\[
J_T=\log(1+D/T),\qquad
F_T(s)=\chi\left(\frac{\log(1+s/T)}{J_T}\right),\qquad
G_T(v)=1-\operatorname{sgn}(v-\omega)F_T(|v-\omega|).
\]
The function $G_T$ is smooth, constant near $\omega$, equal to $2$ on $(-\infty,\omega-D]$ and zero on $[\ell,\infty)$. Since $\ell<0$, $G_T(0)=0$. Its derivative is bounded by $\|\chi'\|_\infty/(TJ_T)$.

At $t=0$ the arguments $x,y$ straddle $\omega$ for either nonzero sign. Let $D_1,D_2$ be their distances to $\omega$, each truncated above at $D$. Their ratio is bounded above and below by positive constants uniformly in the tilt. Indeed, at zero the one-sided limiting ratios are positive and finite by $0<\nu<a$. At $+\infty$ both truncated distances tend to $D$, and at $-\infty$ they tend respectively to $D$ and $\min(D,\omega-\log r)>0$. Continuity handles the intervening compact intervals. Since truncation preserves $F_T$, the bound
\[
|F_T(D_1)-F_T(D_2)|
\le\frac{\|\chi'\|_\infty}{J_T}
\left|\log\frac{T+D_1}{T+D_2}\right|=O(J_T^{-1})
\]
gives $|(G_T(x)+G_T(y))/2-G_T(z)-1|=O(J_T^{-1})$, also valid at zero tilt.

For $\theta\ge\theta_{\mathrm{L}}$ the same tail estimates as in Section~\ref{sec:3} give zero residual for all sufficiently small $T$, with $\theta_{\mathrm{L}}$ independent of $T$ because the constant regions are fixed. For $\theta\le\theta_{\mathrm{L}}$, $B/Z_0$ is bounded since its limit at $-\infty$ is $\rho/r$. As $z_t\ge\ell$, only the two outer terms can change. The common shift is $O(T)$, so the derivative bound adds only $O(J_T^{-1})$ to the residual.

Use \eqref{eq:5} with $G_T$ and $\delta_T=\eta TJ_T$, where $\eta>0$ is fixed with $\eta\|\chi'\|_\infty\le1/2$. Then \mbox{$1/2\le h'\le3/2$}, $E=2\delta_T$ and $\xi_T^\pm=O(\delta_T/J_T)$ by Section~\ref{sec:2}. Thus $C_\pm(T)$ is bounded below by a positive multiple of $J_T\asymp\log(1/T)$.
\end{proof}

\newpage
\subsection{Unequal spacings in the power-law regime}\label{sec:5.2}

\begin{proof}[Proof of the power-law lower bound in Theorem~\ref{res:2}]
Assume $a>b$ and $A<A_*$. The gap \mbox{$P_\infty<\ell$} in \eqref{eq:8} allows a nonzero solution of the limiting cancellation equation. We first construct it and then smooth it near its only singular point.

\smallskip\noindent\textbf{The limiting profile.} On $[P(\ell),\infty)$ choose a smooth function $\psi$ equal to $-\mu^{-2}$ on $[P(\ell),P_\infty]$ and a right neighborhood of $P_\infty$, and equal to $-1$ on $[\ell,\infty)$ and a left neighborhood of $\ell$. Interpolate monotonically between these values. For $v\ge\ell$, $P(v)\in[P(\ell),P_\infty)$, so
\begin{equation}
\psi(P(v))=\mu^{-2}\psi(v). \label{eq:12}
\end{equation}
Extend \eqref{eq:12} to every $v>\omega$ by setting
\[
\psi(P^n(\zeta))=\mu^{-2n}\psi(\zeta),\qquad
P(\ell)\le \zeta\le\ell,\quad n=0,1,\ldots.
\]
Indeed the intervals $[P^{n+1}(\ell),P^n(\ell)]$ cover $(\omega,\ell]$ by \eqref{eq:9}. At each shared endpoint the two values agree, and both definitions are constant near that endpoint on their respective sides. The inverse maps are smooth there since $P'>0$.

Set $\psi(\omega)=0$ and $\psi(v)=-\mu\psi(R(v))$ for $v<\omega$. Then
\begin{equation}
\psi(v)+\mu\psi(R(v))=0\qquad(v\in\mathbb R). \label{eq:13}
\end{equation}
For $v>\omega$ this follows by substituting the left-side definition at $R(v)$ and applying \eqref{eq:12}. Far to the left $\psi=\mu$ since $R(v)\to\infty$.

\smallskip\noindent\textbf{Control at the join.} For $v=P^n(\zeta)$ in the construction, \eqref{eq:9} gives $v-\omega\asymp \varrho^n$ uniformly because $\zeta-\omega\ge P(\ell)-\omega>0$. As $\mu^{-2}=\varrho^\beta$, differentiation on each interval gives
\[
|\psi(v)|\le C|v-\omega|^\beta,\qquad
|\psi'(v)|=\frac{\mu^{-2n}|\psi'(\zeta)|}{(P^n)'(\zeta)}
\le C|v-\omega|^{\beta-1}.
\]
The same bounds hold just to the left by \eqref{eq:13} and $R'(\omega)\ne0$. In particular $\psi$ is continuous at~$\omega$.

\smallskip\noindent\textbf{Smoothing and testing.} With $\chi$ as in Section~\ref{sec:5.1} put
\[
\psi_T(v)=\chi(|v-\omega|/T)\psi(v),\qquad G_T=1+\psi_T.
\]
The preceding bounds and the product rule give
\[
\|\psi_T-\psi\|_\infty=O(T^\beta),\qquad
\|\psi_T'\|_\infty=O(T^{\beta-1}).
\]
Here $\psi_T$ is smooth since it vanishes near $\omega$ and $\psi$ is smooth elsewhere with constant tails. For $T<\ell-\omega$, $G_T=0$ on $[\ell,\infty)$, including zero. At $t=0$, \eqref{eq:13} with $v=x$ and $R(v)=y$ gives
\[
\lambda G_T(x)+\rho G_T(y)-G_T(z)-1=O(T^\beta)
\]
uniformly in both directions. For $\theta$ bounded above, the shift is uniformly $O(T)$ as in Section~\ref{sec:5.1}, and multiplying by the derivative bound adds $O(T^\beta)$. For all sufficiently large positive tilts and small widths, the estimates of Section~\ref{sec:3} put $x_t$ in the fixed left tail where $G_T=1+\mu=1/\lambda$, and $y_t,z_t$ in the zero region. The residual there vanishes.

Use \eqref{eq:5} with this $G_T$ and $\delta_T=\eta T^{1-\beta}$ for a sufficiently small fixed $\eta>0$. We have \mbox{$1/2\le h'\le3/2$}. The construction gives $-1\le\psi\le0$ on the right of $\omega$ and $0\le\psi\le\mu$ on the left. Hence $0\le G_T\le1+\mu=1/\lambda$, with equality in the upper bound on the left tail. Only $c=1$ gives finite error, so $E=\delta_T/\lambda$. Section~\ref{sec:2} now gives $\xi_T^\pm=O(\delta_T T^\beta)=O(T)$. This proves the matching lower bound $C_\pm(T)\gtrsim T^{-\beta}$ and completes Theorem~\ref{res:2}.
\end{proof}

\newpage
\section{Recovery at a prescribed accuracy}\label{sec:6}

The divergence of a linear stability constant leaves open whether sufficiently accurate choices still guarantee accurate recovery uniformly over widths. Define
\[
\mathcal M_\sigma(\tau)=\sup\{E/H:0<T\le d,\ \xi_T^\sigma\le \tau\},
\]
where the supremum includes all admissible candidates, positive curvature caps and selections for that width.

\begin{corollary}[sharp uniform moduli]\label{res:6}
As $\tau\downarrow0$, the two-sided design satisfies
\[
\mathcal M_\pm(\tau)\asymp
\begin{cases}
\tau(1+\log(1/\tau)) & A+r<d,\ a=b,\\
\tau^{1-\beta} & A+r<d,\ a>b,\ A<A_*,\\
\tau & \text{otherwise}.
\end{cases}
\]
For the upward design, $\mathcal M_+(\tau)\asymp \tau$ if $A+r\ge d$. If $A+r<d$, $\mathcal M_+(\tau)\asymp1$.
\end{corollary}

\begin{proof}
The linear upper bounds follow from Theorems~\ref{res:1} and~\ref{res:2} and monotonicity of the stability constants in $T$, which extends boundedness near zero to all $0<T\le d$.

For the upward design below the threshold, $|g'|\le H$ and Lemma~\ref{res:3} give $|g(v)|\le8\varepsilon+H(\ell-\omega)$ for $\omega\le v\le\ell$. The same bound holds for $v\ge\ell$. Substituting in \eqref{eq:3} and using $\varepsilon\le H\tau$ gives
\[
\frac{E}{H}\le\frac{(26+8\rho)\tau+(1+\rho)(\ell-\omega)}{\lambda}.
\]
This bounds the supremum independently of the width.

For the two remaining two-sided upper bounds take $N=N(\tau)$ in \eqref{eq:10}, with $0<\tau\le1$. Since $0\le h',c\le H$, $j$ is $H$-Lipschitz. Thus
\[
|j(P^N(v))|\le9\varepsilon+H\tau\le10H\tau
\]
uniformly on $I$. Equations \eqref{eq:10} and \eqref{eq:11} now give the asserted upper bounds with no dependence on the width.

For the linear lower bounds use the shifted contrast of Section~\ref{sec:4.1} with $\delta=\lambda \tau$. In both constructions of Section~\ref{sec:5} we have $\xi_T^\pm\le C_3T$ for some fixed $C_3\ge1$ and all small $T$. Taking $T=\tau/C_3$ gives admissible examples with $H=3/2$ and respectively $E\gtrsim \tau(1+\log(1/\tau))$ and $E\gtrsim \tau^{1-\beta}$. Finally the fixed example of Section~\ref{sec:3} has positive $E/H$ and arbitrarily small upward discrepancy.
\end{proof}

\section{Examples and comparison with a zero target}\label{sec:7}

For $a=b=1$ and $m=1/4$, the adjusted threshold is $e^\kappa=2/3$, whereas the original-mean threshold is $\sqrt3/2$. At $\kappa=-\log2$, allowing both signs reduces the order from $1/T$ to $\log(1/T)$. Corollary~\ref{res:6} explains why every two-sided example with bounded curvature cap and vanishing discrepancy must have vanishing separation.

Now change only $a$ to $2$. The upward threshold is unchanged, but the second threshold is $A_*=\tfrac12\,3^{-1/3}$. At $e^\kappa=1/2$ we have $A=3/8>A_*$, so the two-sided constant stays bounded. At $e^\kappa=1/5$ we have $A=3/20<A_*$ and $\nu=5/8$, giving $\beta=\log2/\log7$. The two-sided constant then grows as $T^{-\beta}$.

For comparison, at zero target and unequal spacings \cite[Proposition 6]{I2} gives a two-sided bound $2/|\lambda-\rho|$. At fixed $a>b$ and fixed negative contrast, $A_*\to0$ and $A\to e^\kappa>0$ as $m\downarrow0$. Thus sufficiently small positive targets also give boundedness in $T$. Our comparison constants need not be uniform in $m$.

\section*{AI assistance}
ChatGPT developed the original endpoint construction and drafted the manuscript. ChatGPT (GPT-6.3 Astra), including the use of Codex, checked and revised the proofs, developed the equal-spacing contraction argument and smooth logarithmic construction, derived the explicit second threshold, supplied the derivative estimates for the iterated maps and established the matching lower bounds for the uniform moduli. It also checked references, edited the abstract, and prepared and verified the LaTeX source and PDF. Claude Opus 5.6 provided AI review of successive drafts and proposed the self-contained sufficiency proof, the upward upper bound, the equal-spacing logarithmic lower bound, the unequal-spacing classification and its proof strategy, the width-independent nonlinear upper estimates and the constant-order upper bound for upward tests. It also suggested clarifying the limit in the abstract and distinguishing theorem statements from proofs. Gemini 3.1 Pro provided AI review of successive drafts, including the endpoint construction, score estimates, the two-sided classification and the uniform moduli. Both models also checked the manuscript for typographical and formatting errors.
\end{document}